\documentclass[11pt]{article}
\usepackage[margin=.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Proportional cake cutting in linear queries with a uniform high-probability bound}
\author{Zackary Loevseth}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
In the nonatomic Robertson--Webb model with measurable
history-dependent truthful ties, we obtain a randomized protocol
that always terminates and returns a complete exact proportional
allocation into a total of $O(n)$ intervals. Conditional on the
weighted and two-recipient results of Shah's recent preprint,
there are absolute $C,c>0$ and $n_0$ such that the probability
of using more than $Cn$ queries is at most
$\exp(-c\sqrt n)$ for every $n\ge n_0$, uniformly over
the stated profiles and allowed response rules. The construction
combines grouped order-statistic cuts, empirical quantiles,
capped-gain concentration, budgeted weighted calls and a
depth-dependent retry schedule. A separate sign-reversed
round gives the same guarantee for burnt cake. Using the
deterministic completion in Shah's companion paper, the protocol
also uses $O(n)$ cuts on every execution and $O(n)$ evaluations
in expectation. Constants are intentionally very large; this is
a query-complexity existence result, not a practical runtime
bound. The proof is analytical, with partial formal arithmetic
lemmas and independent finite diagnostics.
\end{abstract}

\section{Model and invoked mathematical results}
For $n\ge1$, each agent has a finite nonnegative nonatomic
Borel measure $v_i$ on $[0,1]$. An evaluation asks the value
of an interval; a cut asks for a right endpoint achieving a
feasible specified value from a left endpoint. Any measurable
truthful tie rule may depend on the prior history.
Profiles are fixed, not modified in response to future draws.
Independent uniform real draws and computation are free in
the query model. All evaluations and cuts, including normalization,
guards and abandoned attempts, are counted. Points have zero
measure, so fix a disjoint endpoint convention. Pieces are
finite unions of intervals, possibly empty. Complete allocation
means their partition covers the cake. No density, common
support or hunger assumption is made.

The ordinary criterion is $v_i(P_i)\ge v_i([0,1])/n$;
for burnt cake (costs) it is $v_i(P_i)\le v_i([0,1])/n$.
Shah~\cite{shah}, Section 8 Question 1, asks for a linear
query constant independent of the prescribed fixed confidence
level. The expected-linear result alone does not ensure a
vanishing uniform overrun probability. Our proof uses the
following exact mathematical inputs, for each sign separately:
\begin{itemize}
\item $W$: for $m$ agents on an interval, positive weights
summing to one with largest at most twice smallest,
an almost surely terminating weighted proportional procedure
with uniform $O(m)$ expected queries and $O(m)$ intervals
on every completed run. This is the existing algorithm of
\cite[Lemma 12, Lemmas 19--20, Appendix D]{shah},
with its original fixed parameters and base case. In
particular $W$ does not use our new theorem.
\item $S$: a two-agent proportional split in prescribed
positive complementary proportions bounded away from
0 and 1, with uniform $O(1)$ expected queries and at
most seven intervals on completion, by
\cite[Proposition 8 and Appendix C]{shah}.
\end{itemize}
The cited profile-uniform expectations apply for the allowed
tie rules. This is essential: a bound averaged only over
profiles would not justify the subsequent conditioning.
The independent review checked their stated hypotheses in the
version 1 source, but did not machine-certify the cited algorithms.
The fallback for the tail result is the deterministic
procedure of \cite[Proposition 7]{shah}; a stronger
cut guarantee uses the different completion in
\cite[Lemmas 1,4 and Section 8]{companion}.
These are explicit dependencies, not results proved here.

\begin{theorem}\label{thm:main}
Under the model and cited inputs above there are absolute
constants $C,c>0$ and $n_0$ and randomized protocols for both
signs, which on every run terminate and output a complete
exact proportional division into a total of $O(n)$ intervals.
If $Q$ counts all queries, then for every $n\ge n_0$,
\[
 \sup_{(v_i),\,\mathrm{allowed\ ties}}\Pr(Q>Cn)
 \le \exp(-c\sqrt n).
\]
With the companion completion, the worst-case number of
cuts is $O(n)$ and the expected number of evaluations is
$O(n)$ for either sign.
\end{theorem}
The tail implies the weaker frozen $\exp(-c n^{1/4})$
ordinary-cake target. We prove the weighted construction
with normalized weights in a factor-two range; the original
equal-share problem follows as below.

\section{Guarded attempts and zero-total agents}
Query each original total once. For ordinary cake give
zero-total agents empty pieces; solve the remaining $m$
positive agents' equal-weight problem, since $1/m\ge1/n$.
If all totals vanish give the cake to the first agent.
For burnt cake, if a zero-total agent exists give her the
whole cake, others empty. A remaining singleton needs no
division. Normalize each positive total to one.

On restricted intervals use affine coordinates and query
local totals before normalization. For a contested interval,
if either total vanishes give the interval to a positive
owner for ordinary cake or a zero-cost owner for burnt cake;
when both vanish break ties by index. For a rightward
cut in a restricted interval, evaluate remaining mass
before issuing it (one extra query suffices); return local
endpoints for zero or full targets. Every strict interior
feasible target forces a truthful cut within that interval.
Do not issue infeasible queries. Copies of agents are distinct
labels routed to the original measures until joined to the
immediate parent.

Use fixed index order to resolve arbitrary choices, map a
uniform value 1 to the final index and sample directly from
an ordered eligible index set when required; measure
eligibility for list probes is checked only after the probe.
Reject detectable degenerate random constructions and count
logical queries, including simulated ones at virtual junctions;
a redundant physical evaluation may be charged instead.
Charge every randomized trial, including its entry, so an
exceptional tape cannot spend infinitely long on uncharged
trials. Source routines have finite work between charged
queries (their potentially repeated trials use queries).
Use a hard cap inclusive of verification; reject exhausted
or invalid outputs. Verify partition coverage, interval count,
and each assigned interval's recipient value to check
required guarantees. This costs $O(m)$ for a completed $W$
call and $O(1)$ for $S$. These guards handle the distinction
between almost sure source termination and all-tapes
termination of our bounded attempts. One need not detect
all nonunique CDF ranks.

For a cell with at most $Dg$ agents for fixed $D$,
choose an absolute $A$ sufficiently large that a fresh
guarded $W$ attempt with cap $Ag$ has success probability
at least $1/2$, conditional on any fixed previous history.
Indeed Markov's inequality applies to the uniform expected
cost including guards, trial charges and verification.
The measurability rule continued after a fixed history is
another allowed rule. Analogously each $S$ attempt has
a constant budget and conditional success at least $1/2$.

\begin{lemma}\label{lem:batch}
At most $M$ adaptively determined jobs, each admitting
attempts with cost at most $L$ and conditional success
probability at least $1/2$, can be attempted in sequence
with total budget $4ML$ and failure probability at most
$\exp(-M/4)$.
\end{lemma}
\begin{proof}
Attempt the current job until success then move to the next.
Fail if unfinished after $4M$ attempts. Pad successes after
completion by ones. If the conditional success probabilities
are at least $p$, iteration of conditional expectation gives
$E\exp(-\sum_{i=1}^t X_i)\le
\exp(-(1-1/e)pt)$ for the padded success indicators.
Markov's inequality with $t=4M,p=1/2$ proves the claim.
\end{proof}
We use the usual multiplicative Chernoff bounds for sums of
independent variables in $[0,1]$, from the convex chord
bound on their exponentials. Conditional versions for
success indicators follow by iteration as in the lemma.

\section{Weighted round}
On $k$ agents let $m_i$ be normalized measures,
of values for ordinary or costs for burnt cake.
Let weights $w_i\in[a,2a]$ sum to one, with
$a=\min_i w_i$, hence $1/(2k)\le a\le1/k$.
A round should produce a complete provisional partition
$P_i$ and amounts $x_i\in[0,w_i]$ summing to
$\gamma$ with
\begin{equation}\label{eq:round}
 \gamma m_i(P_i)\ge x_i\quad\text{(ordinary)},\qquad
 \gamma m_i(P_i)\le x_i\quad\text{(burnt)}.
\end{equation}
We also require at most $6(b+1)$ partial amounts, each
$0<x_i<w_i$ satisfying $x_i\le5w_i/8$.
For all sufficiently large $k$ we establish a single
$O(k)$-budget round, producing $O(k)$ intervals on
success and failing with probability $\exp(-\Omega(\sqrt k))$.
Use
\[
 \delta=2^{-14},\quad\gamma=\delta/128=2^{-21},
 \quad q=256\gamma,\quad
 g=\lceil\sqrt k\rceil,\quad b=\lfloor k/g\rfloor,
 \quad s=g/k,\quad Z=1+bs\le2.
\]
For large $k$, $b\asymp\sqrt k$ and $1/2\le bs\le1$.

\subsection{Grouped cells and empirical quantiles}
Draw $bg-1$ independent points from the average measure
$\mu=k^{-1}\sum_i m_i$ by fresh uniform agent indices and
uniform prefix ranks. Nonunique prefix ranks of a continuous
CDF are countable: each nontrivial flat interval contains a
rational. Thus each fresh inverse draw has the required
conditional law even under adaptive ties and for copies.
The conditional law $\mu$ is unchanged at every sample.
Sort the points and take ranks $g,2g,\dots,(b-1)g$ as
internal boundaries of $b$ cells $I_j$.
Reject duplicate or endpoint samples. Write
$m_{ij}=m_i(I_j)$ and $\mu_j=\mu(I_j)$.
Except with probability $\exp(-\Omega(g))$,
\begin{equation}\label{eq:mass}
 \mu_j\le8s\quad\text{for every }j.
\end{equation}
Indeed the cumulative $\mu$ ranks are independent uniforms.
Their $bg$ elementary spacings are exchangeable by the
constant density on the ordered simplex. Each cell groups
$g$ consecutive spacings, including the last. Its mass has
the law of the $g$th order statistic of $bg-1$ uniforms.
If $8s<1$, the count of ranks at most $8s$ is binomial
with mean $(bg-1)8s\ge4g$ for large $k$. The lower tail
below $g$, with a union bound over $b$ cells, proves the
claim. Otherwise the claim is immediate.

Independently sample $g$ agents with replacement, evaluating
each on every cell. In cell $j$ let $\theta_j$ be the
$\lceil\delta g\rceil$th best sampled entry, where better
means larger for values and smaller for costs.
Conditional on the cells, with failure probability
$\exp(-\Omega(g))$ all cells satisfy
\begin{equation}\label{eq:quant}
 \#\{i:i\text{ weakly better than }\theta_j\}\ge\delta k/2,
 \qquad
 \#\{i:i\text{ strictly better than }\theta_j\}\le2\delta k.
\end{equation}
Rank agents best first with index tie-breaking.
Failure of the first requires at least $\lceil\delta g\rceil$
draws from the fixed prefix of size $\lceil\delta k/2\rceil-1$;
failure of the second requires fewer than $\lceil\delta g\rceil$
draws from the first $\lfloor2\delta k\rfloor$ ranks.
Their respective binomial mean bounds are $\delta g/2$
from above and $3\delta g/2$ from below for large $k$.
Chernoff and a union bound apply to repeated samples and
ties. Shared samples across cells need not be independent.

For ordinary cake put $H=32s/\delta$ and
$d_j=\theta_j/\max(1,\sum_h\theta_h)$.
For burnt cake put $H=16s$ and $d_j=\theta_j$.
Under \eqref{eq:mass}--\eqref{eq:quant}, ordinary
$\theta_j\le2\mu_j/\delta\le H/2$ and $\sum d_j\le1$;
burnt $(1-2\delta)\theta_j\le\mu_j$ implies
$\theta_j\le H$ and $\sum d_j\le2$.
Check these explicit bounds on the measured thresholds
and reject if they fail; the protocol does not evaluate
$\mu_j$ or test the statistical events themselves.

\subsection{Disjoint lists}
For each cell seek $h_j=\lceil2\gamma d_j/a\rceil+1$
distinct agents weakly better than $d_j$, with disjoint lists.
Reject if $\sum_j h_j>\delta k/4$; on the good events
$\sum_jh_j\le8\gamma k+2b\le\delta k/4$.
Fill slots successively by probing a uniform unlisted agent,
with replacement on a failed probe, and evaluating her
cell mass. Under \eqref{eq:quant}, even after all earlier
removals conditional acceptance is at least $\delta/4$.
Using at most $\lceil8k/\delta\rceil$ probes, reject
if incomplete. The padded conditional success estimate
gives failure at most $\exp(-\Omega(k))$ on good events,
as at most $k$ successes are needed. More than three quarters
of agents remain unlisted.

\subsection{Suggestions, load and gain}
Let $\Delta=1-\sum_jd_j$ for ordinary cake and
$\Delta=(\sum_jd_j-1)_+$ for burnt cake.
When $\Delta=0$ skip suggestions. Otherwise each unlisted
agent participates independently with probability $q$ and
suggests a cell. All nonwinning suggestions have zero load,
amount and gain. Query the chosen cell mass $v=m_{ij}$;
ties with the threshold are nonwins.

For ordinary cake $d_j=\theta_j$ when $\Delta>0$.
Choose $j$ with probability $(v+s)/Z$ using a point from
agent $i$'s measure with probability $1/Z$, otherwise
a uniform cell. This requires at most one cut.
On a strict win $v>d_j$, set
\[
 e_{ij}=\min(v,H),\quad y_{ij}=\frac{w_i v}{2(v+s)},
 \quad u_{ij}=y_{ij}/e_{ij},\quad
 G_{ij}=ku_{ij}(e_{ij}-d_j).
\]
Here $y_{ij}\le w_i/2$. If $v\le H$ then
$u_{ij}\le1/[k(v+s)]$; otherwise $u_{ij}\le1/(kH)$.
Thus $u_{ij}\le1/g$. The conditional expected gain
given participation obeys
\[
 E G_i=\frac{kw_i}{2Z}\sum_{v>d_j}v(1-d_j/e_{ij})
 \ \ge\ \frac1{16}\sum_j(m_{ij}-d_j)_+
 \ \ge\ \Delta/16.
\]
For $v\le H$ the summand equals $v-d_j$, otherwise it
is at least $v/2$ since $H\ge2d_j$.
The last bound uses $\sum_jm_{ij}=1$, however small
$\Delta$ is. Multiplying load by the draw probability
gives $w_iv/(2Ze_{ij})$, so the per-cell expected
total load, including participation, is bounded by
\[
 \frac qk\left(\#\{i:m_{ij}>d_j\}
 +\sum_i m_{ij}/H\right)
 \le q(2\delta+\delta/4)\le\gamma/4 .
\]

For burnt cake choose $j$ uniformly. On a strict win
$v<d_j$ set
\[
 u_{ij}=w_i/(2H),\quad y_{ij}=v u_{ij},\quad
 G_{ij}=ku_{ij}(d_j-v).
\]
Again $y_{ij}\le w_i/2$, and $u_{ij}\le1/(16g)$.
The expected gain per participant is
\[
 \frac{kw_i}{2Hb}\sum_j(d_j-m_{ij})_+
 \ge\Delta/64
\]
since $Hb=16sb\le16$. Equation \eqref{eq:quant}
bounds expected per-cell load by
$q(2\delta k)/(16gb)\le q\delta/4\le\gamma/4$.
A zero-cost strict win can carry load with amount zero
and must be retained.

Condition on the history through list completion.
Fresh suggestions are independent in these formulas,
including when several logical copies represent one agent.
The inverse-draw property ensures tie rules do not change
the cell law. Boundary points use their unique assigned
cell and the actual measured mass. Reject if any cell's
total load exceeds $\gamma$. Scaling by $g$ gives
independent variables in $[0,1]$ with summed mean
at most $\gamma g/4$, hence overload probability
$\exp(-\Omega(g))$ after union over $b$.

For analysis only cap each gain at $\Delta/s$.
Every cell has draw probability at least $s/2$
conditional on participation. If some option exceeded the
cap its contribution to capped expectation alone is at
least $\Delta/2$; otherwise no cap changes the gain.
Hence the expected total capped gain, including
nonparticipation, is at least
\[
 (3k/4)q\Delta/64=3\gamma k\Delta .
\]
Divide by $\Delta/s$: the independent variables
are bounded by one with summed mean at least
$3\gamma g$. The probability the actual gain is
less than $\gamma k\Delta$ is $\exp(-\Omega(g))$.
Reject if actual, uncapped gain is insufficient.
The argument does not deteriorate for arbitrarily
small positive $\Delta$. Overload and gain estimates
are union-bounded, not conditioned on each other.

\subsection{Filling, rounding and local realization}
Give each used suggestion its amount $y_{ij}$.
Fill each cell's remaining load to $\gamma$ using
its list. For $d_j>0$ each list member can take
up to $w_i/(2d_j)$ load, enough by the definition
of $h_j$. For $d_j=0$ put remaining load on the first
listed agent.

In ordinary cake, record value $e_i=d_j$ for the listed
agents and $e_{ij}$ for used suggestions. A listed
agent's amount is her load times $d_j$. Omit agents
with zero recorded values from their groups.
The total amount is $\gamma\sum_jd_j+\sum G/k\ge\gamma$.
Reduce amounts to total $\gamma$ in fixed index
order, preserving nonnegativity. Each cell then
has $\sum_i x_i/e_i\le\gamma$ with
$0<e_i\le\min(m_{ij},H)$ for group members;
ungrouped agents have zero amounts.

For burnt cake, each listed agent's amount is her load
times actual cost $m_{ij}\le d_j$. Total amount is
at most $\gamma\sum_jd_j-\sum G/k\le\gamma$.
Increase amounts to total $\gamma$ in fixed order
subject to caps $w_i/2$, using even agents outside the
groups if needed; total capacity is $1/2\ge\gamma$.
Retain all list members and used suggestions in their
groups, including zero-cost members. Each cell
then has a zero-cost member or $\sum_i x_i/m_{ij}\ge\gamma$,
and all member costs there are at most $H$.
Ungrouped agents form an extra group.

Groups are disjoint and all amounts are in
$[0,w_i/2]$ before rounding. Order each cell group
by decreasing recorded value, or increasing cost;
order the extra group by index. For a group of
total $X=0$ do nothing. If $0<X<a/8$ give $X$
to its first agent. Otherwise, following
\cite[Lemma 16]{shah}, give full weights to the
longest initial segment totaling at most $X-a/8$,
then fill in order to half weights until $X$ is
reached. The remainder after the full segment lies in
$[a/8,17a/8)$, since a next agent exists and her weight
is at most $2a$. The new capacities dominate the
original half weights, and every prefix amount can
only increase. If the last positive amount is less
than $a/8$, move it to the preceding half-filled
agent, whose existence follows from the lower bound
on the remainder. This transfer also increases
prefix sums and keeps the partial cap at $5w_i/8$.
At most six agents per group are partial, since each
fully half-weight entry consumes at least $a/2$ of
the bounded remainder. When $X\ge a/8$ all positive
amounts are at least $a/8$.

At fixed total, by summation by parts increasing prefix
sums decreases a dot product with nondecreasing
coefficients and increases it with nonincreasing
coefficients. Thus the reciprocal recorded-value
inequality is preserved for ordinary cake and
the reciprocal positive-cost inequality for burnt cake.
A zero-cost member remains available. Again denote
rounded amounts by $x_i$.

For ordinary cake put $f_i=x_i/(\gamma e_i)$ for positive
amounts. The fractions sum to at most one. If there
are no positive amounts give the whole cell to any
agent; if only one, give her the cell. Otherwise
increase fractions to sum to one. A weighted allocation
meeting the fractions of respective cell values yields
\eqref{eq:round}.

For burnt cake give the cell to a zero-cost member if
one exists. Otherwise use $f_i=x_i/(\gamma m_{ij})$
for positive amounts, summing to at least one. If
one fraction is at least one assign her the cell.
Otherwise take the shortest prefix reaching one, divide
its fractions by the prefix sum (less than two), and
assign to those agents. Meeting those upper bounds
implies \eqref{eq:round} because the fractions decreased.
The extra group gets no cake; disjoint groups ensure
no burnt recipient incurs cost in another cell.

In any genuine multi-recipient cell $X\ge a/8$.
Each initial positive fraction was at least
$(a/8)/(\gamma H)\ge\delta/(512\gamma g)$;
after any prefix normalization a selected fraction is
therefore at least $h=\delta/(1024g)$.
Replace resultant local weight $f$ by
$\lfloor f/h\rfloor$ equal copies of that agent.
Each copy has weight in $[h,2h)$ and total copies
in a cell are at most $1/h=O(g)$.
Apply the corresponding $W$ to the local normalized
restrictions, with zero-total guards, and join copies.

Use Lemma~\ref{lem:batch} with $M=b$ and $L=Ag$ (skip
trivial jobs). The realization phase costs $O(bg)=O(k)$,
gives $O(k)$ intervals on success and fails with
probability $\exp(-\Omega(b))$.
All preceding work costs $O(k)$, since there are
$gb$ quantile evaluations and bounded probing.
Crucially every accepted transcript satisfies the
measured comparisons, guards, actual load and gain tests
and the rounding and realization conditions. The good
statistical events certify probability of acceptance,
not correctness conditional on it.

\section{Recursion, merging and retry budget}
Following \cite[Algorithm 1]{shah}, set
$\eta=1/256$, $\alpha=12\eta=3/64$ and
choose fixed $B$ with $(1-\gamma/2)^B\le\eta$.
Choose an absolute cutoff $k_0$ so at all
$k\ge k_0$, rounds on at least $\eta k$ agents
meet the preceding size conditions and
$6B(\sqrt k+1)\le\eta k$. Below the cutoff
use bounded attempts at $W$ directly.

At a nonbase node of size $k$, initially all agents
are active. Do at most $B$ rounds while at least
$\eta k$ remain active. At round $t$ let $W_t$
be the sum of their original node weights. Use weights
normalized by $W_t$ and record the provisional
division with coefficient $\gamma W_t$, extending
it by empty pieces to inactive agents. Remove each
agent with positive amount $x_i$, leaving her
remainder $r_i=w_i-W_tx_i$. At the end active
agents have $r_i=w_i$. Each round settles
$\gamma W_t$ and removes at least fraction
$\gamma/2$ of its participants because their normalized
weights are at most twice reciprocal participant count.
At most $\eta k$ remain active; at most $\eta k$
additional agents have positive partial remainders
by the cutoff and the partial cap.

Every positive $r_i\in[3a/8,2a]$.
Their sum $R$ satisfies $(1-\gamma)^B\le R\le1-\gamma$,
since at each round at most $\gamma$ of the remaining
total is settled and the first settles $\gamma$.
For each positive remainder create
$\lfloor8r_i/(3a)\rfloor$ copies of weight
$r_i$ divided by this count and by $R$.
These weights sum to one and lie within factor two;
each original remainder generates at most six copies.
Recurse once on at most $\alpha k$ agents; join
copies to obtain division $Q$ with coefficient $R$.

To merge complete partitions with coefficients $p,p'$,
refine at all their boundaries, coalescing coincident
ones. If the owners agree on a refinement interval,
retain that owner. Otherwise split between the two
owners in proportions $p/(p+p')$ and $p'/(p+p')$
using the corresponding $S$ and the local zero-total
rule stated above. Additivity gives each owner
the required weighted average of her two previous
contributions (lower for ordinary, upper for burnt).
The combined coefficient is $p+p'$.
Combine all recorded divisions first and add $Q$
once, last. Each recorded coefficient is at least
$\gamma\eta/2$ because $W_t\ge\eta/2$, and
$R\ge(1-\gamma)^B$. The combined coefficients
sum to one, so the two split proportions are uniformly
bounded away from zero and one. The recursive term
contributes $r_i$ and the recorded terms contribute
$w_i-r_i$ to the appropriate inequality. This
proves exact weighted correctness by induction.

Two partitions with $E,F$ intervals refine into at
most $E+F$ intervals, and the resulting output
has at most $7(E+F)$. Since $B$ is fixed, the
recorded divisions combine into $O(k)$ intervals.
The child contributes at most $7D\alpha k$ if the
inductive bound on its output is $D$ times its size.
As $7\alpha=21/64<1$, some fixed $D$ works with
the base bound supplied by $W$. Thus every
sequence of successful local splits incurs at most
$D'k$ contested jobs for some constant $D'$.
Process all contested splits as one adaptive batch
of Lemma~\ref{lem:batch}, with $M=\lceil D'k\rceil$
and constant $L$ for each $S$ attempt.
The batch costs $O(k)$ and has failure
$\exp(-\Omega(k))$; discard only its own partial
results if that combination attempt fails.

Let $n$ denote the original input count throughout.
At any nonbase node of size $k$, allow each requested
round and combined batch separately at most
\[
 t_k=\lceil\sqrt{n/k}\rceil
\]
fresh attempts, retaining all step inputs and the
already computed child when retrying a combination.
Each round has conditional failure
$\exp(-c_0\sqrt k)$ for some absolute $c_0>0$,
because its active size is at least $\eta k$.
The combined batch has this bound as well.
The one base node uses $t_k$ bounded attempts
at $W$, each with conditional failure at most $1/2$;
decrease $c_0$ to satisfy the same bound on
$1\le k<k_0$. Repeated conditioning bounds
exhaustion of any reached step by $\exp(-c_0\sqrt n)$.
There is a single chain, with node size at depth $d$
at most $n\alpha^d$. Each attempt costs $O(k)$.
Even if all attempts are used, total fast cost is
\[
 O\left(\sum_d(k+\sqrt{nk})\right)
 \le O\left(n\sum_{d\ge0}
 (\alpha^d+\alpha^{d/2})\right)=O(n).
\]
There are $O(1+\log n)$ steps, since $B$ is fixed.
By padding unreached steps as no failure, a union bound
gives exhaustion probability at most $\exp(-c\sqrt n)$
for some absolute $c>0$ and sufficiently large $n$.
It also covers a small initial surviving count $m<n$.

\section{Fallback and explicit magnitude of constants}
On exhaustion discard partial work and restart deterministic
allocation of the original normalized equal-share problem;
queries do not commit allocations. For the primary tail
and all-tapes termination, \cite[Proposition 7]{shah}
suffices (Even--Paz, for ordinary and burnt cake as
specified in the source). For the additional cut guarantee
instead invoke the Late--Early deterministic completion
of \cite[Lemma 4]{companion}, starting with the whole
interval, separator 1, all agents in its class $T$ and
empty $U$. Use the surviving $m$ as its denominator,
retaining original $n$ for the fast budget.
After zero-total preprocessing it supplies a complete
connected division with at most $33(m-1)$ cuts for
$m\ge2$ and $O(m^2)$ evaluations; no hunger
assumption applies. For burnt cake use
\cite[Lemma 1]{companion} only on this connected
prefix-query ordinary completion, not on our disconnected
fast protocol. The independent review specifically
checked this dependency including virtual prefix boundaries
and truthful plateau responses. The fast burnt round
has its own proof above.

Every branch is now finite even on exceptional tapes
and the final allocation is complete and proportional.
The fast budget is a fixed linear amount; taking $C$
to dominate it, $Q>Cn$ requires exhaustion.
With companion completion the worst-case cuts are
$O(n)+O(m)=O(n)$ and expected evaluations
$O(n)+O(m^2)\exp(-c\sqrt n)=O(n)$. No independence
of fallback cost and exhaustion is required.
This proves Theorem~\ref{thm:main}.

For clarity, the independent review supplies conservative
constants, not optimized ones. In one round with
$g\ge2^{28}$, its direct Chernoff estimates yield
total failure at most
\[
 (4b+3)\exp(-\gamma g/2)\le\exp(-\gamma g/4).
\]
Specifically the grouped-spacing, two quantile, list,
overload, gain and batch failure bounds are respectively
$b e^{-3g/2}$,
$b e^{-\delta g/8}+b e^{-\delta g/16}$,
$e^{-k/4}$, $b e^{-9\gamma g/16}$,
$e^{-7\gamma g/8}$ and $e^{-b/4}$.
They follow by the exponential chord estimates using
the preceding mean bounds (for lower tails, negative
exponents are iterated when conditions are history
dependent). At $g\ge2^{28}$,
$b\ge g-2$ and $\log(7g)\le\gamma g/4$.
A sufficient choice is
\[
 B=2^{25},\quad k_0=2^{76},\quad
 c_0=2^{-39},\quad n_0=2^{96},\quad c=2^{-40}.
\]
Indeed $B\gamma/2=8$, $e^{-8}<\eta$ and at
$k\ge k_0$ the required partial-count condition holds.
Each performed round has $g\ge\sqrt k/16\ge2^{34}$.
The combination batch can pad to a job cap at least $k$
and has failure at most $e^{-k/4}$. At the base,
$c_0\sqrt k\le1/2<\log2$. The round bound
$e^{-\gamma\sqrt k/64}$ and the other bounds
are at most $e^{-c_0\sqrt k}$.
At $n\ge n_0$ the log of
$(B+1)(1+\log_2n)$ is below $c_0\sqrt n/2$
(the inequality already holds at $n_0$ and the latter
grows faster). This gives $c=c_0/2$.
If $A$ bounds the per-size cost of attempted rounds,
combination batches and base attempts including all
verified source budgets and interval constants, one
may take $C=1+3(B+1)A$, since the two geometric
series sum to less than three. No practical
numerical bound on $A$ is claimed. These enormous
constants emphasize that our asymptotic query
guarantee is not an efficient implementation proposal.

\section{Evidence and limitations}
The mathematical result is not derived from finite tests.
The archived exact author diagnostics compare two
implementations of the capped-gain formulas over
31,815 local cases (23,115 ordinary and 8,700 burnt),
agreeing on 36 aggregate count/minimum/sum rows,
not a pairwise trace. Separate checks cover 73,272
rounding cases and 8,912,896 ordered rank samples.
The independent model-based review tested the
following auxiliary cases with exact arithmetic:
\begin{center}\small
\begin{tabular}{lr}
\toprule
Diagnostic & Count\\\midrule
Grouped spacing surrogate grid subsets &87,484\\
Quantile rank multisets and tie patterns &486,528\\
Compressed cyclic mass/weight cases &2,160\\
Rounding and residual splitting pairs &259,167\\
Geometric retry chains &2,095\\
Companion virtual partitions &114,129\\
Companion rank-test patterns &262,143\\
Companion group-class/index cases &57,224\\
\bottomrule
\end{tabular}
\end{center}
These are finite stress cases of local inequalities and
combinatorics, including extremely small positive
surpluses. No Monte Carlo inference about the rare
failure tail or simulated full protocol is asserted.

The original Lean 4.37.1 with Std checked five auxiliary
results: cleared-denominator gain inequalities for values
and costs, capped-gain inequality given per-entry bounds
and signed-sum premise, and the budget and interval
induction steps. The independent review also checked
the dependency reports of two helper lemmas. All
reported dependencies are subsets of \emph{propext},
\emph{Classical.choice} and \emph{Quot.sound}.
No procedure semantics, affine oracle restrictions,
adaptive probability theory, source routine, all-tapes
termination or full theorem is formalized by these files.
Archived computations and Lean transcript matched the
independent replay; no heavy replay or new proof search
was performed for this manuscript.

\section{Prior work and publication scope}
The cited work already provides the model, weighted
recursion, gain capping, rounding, two-agent splits
and expected-linear weighted procedure. The candidate
contribution is the combination of grouped spacings,
common measured empirical thresholds, concentration
of load and gain, budgeted calls on growing local groups
and depth-dependent retries. The companion paper
already gives the implication from a suitable cut tail
to the all-executions cut guarantee. High-probability
approximately proportional division has earlier
precedents~\cite{approx}; the present guarantees
are exact. Neither deterministic near-linear
evaluation tradeoffs nor connected fast protocols
are resolved by this result.

Original and independent reviews checked the cited
versioned sources and targeted related-work searches.
Incomplete access and recent publication dates preclude
any certified priority or general claim of first discovery.
The mathematical conclusion is conditional on the
specified cited inputs and query model. The original
proof, finite diagnostics, formal sources and independent
review remain private; supplementary release requires
separate review of rights and contents.

\paragraph{Author contribution and AI workflow.}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. The mathematical development, computational checks and preparation of this text used AI assistance. Separate automated reviews examined the mathematical arguments and exact evidence. These checks do not constitute human peer review.


\begin{thebibliography}{9}
\raggedright
\bibitem{shah}
Nisarg Shah, \emph{Proportional Cake Cutting in Linear
Expected Queries}, arXiv:2612.40953v1 (24 December 2026),
Sections 2--8, Appendices A--D.
\href{https://arxiv.org/abs/2612.40953v1}{Versioned record}.
\bibitem{companion}
Nisarg Shah, \emph{Proportional Cake Cutting With Linear
Cuts and Near-Linear Evaluations}, Hexagon 2612.07187v1,
Lemmas 1 and 4 and Sections 8--9.
\href{https://hexagonmath.org/abs/2612.07187v1}{Versioned record}.
\bibitem{approx}
Edmonds, Pruhs and Solanki,
\emph{Confidently Cutting a Cake into Approximately Fair Pieces}
(2008).
\href{https://doi.org/10.1007/978-3-540-68880-8_16}{DOI}.
\end{thebibliography}
\end{document}